\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,longtable,array,calc,xcolor,hyperref}

\definecolor{nav}{RGB}{19,75,91}
\hypersetup{colorlinks=true,urlcolor=nav,linkcolor=black,citecolor=nav,pdfauthor={Jiarui Zhang},pdftitle={A logarithmic correction for a critical Monge-Ampere solution in a quadrant}}
\begin{document}
\begin{center}
{\small\sffamily\color{nav} PREPRINT\qquad JANUARY 2027\par}
\vspace{10pt}
{\LARGE\bfseries\color{nav} A logarithmic correction for a critical\\[3pt]Monge--Ampère solution in a quadrant\par}
\vspace{8pt}
{\large \href{https://orcid.org/0009-0007-3220-6520}{Jiarui Zhang}\par}
\end{center}
\begin{abstract}
We construct a convex solution of the planar Monge-Ampere equation with determinant one and quadratic boundary values in a quadrant. The solution is negative near the vertex along the diagonal. Its first correction to the quadratic profile at infinity has coefficient minus pi over two in front of the product of the coordinates divided by the logarithm of the radius. An Euler integral gives both the boundary parametrization and a uniform additive error estimate.
\end{abstract}
\section{A critical Dirichlet problem}
Let $\Omega=(0,\infty)^2$, $Q=(x^2+y^2)/2$ and $R=(2Q)^{1/2}$.
We seek a continuous convex function on $\overline\Omega$ with
\[
              \det D^2U=1\quad\text{in }\Omega,\qquad
              U=Q\quad\text{on }\partial\Omega .
\]
Le and Savin \cite[Theorem 1.3]{LS} show that the nonnegative solution
at this constant is $Q$. Their classification allowing a conical vertex in
Proposition 4.6 treats the subcritical range. Huang and Shen \cite{HS}
study expansions in cones. We consider a solution that takes negative
values, and its behavior far from the vertex.

\medskip\noindent\textbf{Theorem.}
For each $A>0$ the construction below gives a smooth strictly convex
solution in $\Omega$, negative on a short diagonal segment issuing
from the origin. These solutions are dilations of one another. Uniformly
up to the two edges, as $R\to\infty$,
\[
 U(x,y)=Q-\frac{\pi xy}{2\log R}
       +O_A\left(\frac{R^2\log\log R}{(\log R)^2}\right).
\]
The error is additive. We make no classification assertion.

\section{Holomorphic data and boundary values}
On the plane slit along $(-\infty,-1]$ use principal branches and set
\[
 f(z)=\frac A\pi\int_0^1
 \frac{dr}{\sqrt{r(1-r)}\,\sqrt{1+(z-1)r/2}},
 \qquad \Phi(z)=\int_1^z f(w)\,dw.
\]
This Euler integral is $A\,{}_2F_1(1/2,1/2;1;(1-z)/2)$.
The hypergeometric equation gives $((z^2-1)f')'+f/4=0$.
Since $f$ is regular at 1 we have
\begin{equation}\label{ode}
                 (z^2-1)\Phi''+\Phi/4=0 .
\end{equation}
At $-1$ the two indicial roots for $f$ are zero. Hence $f$ has
at most a logarithmic singularity there and $\Phi$ extends continuously
from either side.

Put $g(z)=-\Phi(-z)$, $h(z)=\Phi(z)$ for $\operatorname{Im}z>0$, and
$(x,y)=(\operatorname{Im}g,\operatorname{Im}h)$.
For $s>1$ put $b=(1+s)/2$. The imaginary part of $f(-s-i0)$ equals
\[
 \frac A\pi\int_{1/b}^1\frac{dr}{\sqrt{r(1-r)(br-1)}}=f(s)
\]
by $r=(1+(b-1)t)/b$. The boundary limit follows by domination by
the displayed type of integrable square-root singularity on either
side of $1/b$. Integration and reflection give the boundary map
\[
 s\mapsto
 \begin{cases}
   (\Phi(s),0)&s>1,\\
   (0,0)&|s|\le1,\\
   (0,\Phi(-s))&s<-1.
 \end{cases}
\]
The real part of $f$ is positive off the slit by the integral.
Moving vertically from the real axis shows that both coordinates
are positive inside, since $g'=f(-z)$ and $h'=f(z)$.

\section{Inversion and the potential}
We first control infinity. Substitution $\Phi(z)=\sqrt z\,F(1/z)$
in \eqref{ode} gives a regular singular point with double exponent
zero. More explicitly, for $w=1/z$ the equation becomes
\[
           (1-w^2)(w^2 F''+w F')+w^2 F/4=0.
\]
The regular series has only even powers by the recursion. Reduction
of order integrates $1/(w F_0^2)$ for the regular solution $F_0$
normalized at zero, giving a logarithm plus an even analytic series.
Thus, with real $C>0$ and $k$,
\begin{equation}\label{large}
 \Phi(z)= C\sqrt z\,\big(\log z+k+O(|z|^{-2}\log|z|)\big).
\end{equation}
Indeed, for large positive $z$, the integral for $f$ over $[2/z,1/2]$
is bounded below by a positive constant times $z^{-1/2}\log z$, so the
logarithmic coefficient is positive. Convergence of the series makes
the error uniform on the cut exterior, including one-sided limits.

For $z=t e^{i\omega}$, put $L=\log t+k$, $c=\cos(\omega/2)$ and
$s=\sin(\omega/2)$. Taking $\arg(-z)=\omega-\pi$ gives
\begin{equation}\label{point}
 \frac{(x,y)}{C\sqrt t}=(Lc+(\pi-\omega)s,Ls+\omega c)
                               +O(t^{-2}\log t).
\end{equation}
Consequently $R\to\infty$ uniformly with $|z|$. The finite boundary
maps into the axes, so the map to $\Omega$ is proper.
The Euler integral places $\arg f(z)$ strictly between $-\omega/2$
and zero. Reflection gives $0<\arg f(-z)<(\pi-\omega)/2$.
In particular
\[
 J=\det\frac{\partial(x,y)}{\partial(\operatorname{Re}z,\operatorname{Im}z)}
   =\operatorname{Im}(g'\overline{h'})>0 .
\]
A proper local diffeomorphism has open and relatively closed image
and is a covering of that image. The quadrant is simply connected,
so the map is a diffeomorphism.

Write $H=\operatorname{Re}h$, $G=\operatorname{Re}g$. Equation
\eqref{ode} gives $W=h g'-g h'=2\Phi(0)f(0)<0$, by constancy
and evaluation at zero. Define
\[
            2U=xH-yG+W\operatorname{Im}z.
\]
Taking imaginary parts in $h\,dg-g\,dh=W\,dz$ yields
$2(H\,dx-G\,dy)-d(xH-yG)=W\,d\operatorname{Im}z$.
Therefore $\nabla U=(H,-G)$, and the real Jacobians give
\[
 D^2 U=\frac1J
 \begin{pmatrix}|h'|^2&-\operatorname{Re}(h'\overline{g'})\\
 -\operatorname{Re}(h'\overline{g'})& |g'|^2\end{pmatrix}.
\]
This matrix is positive definite of determinant one. The boundary
map gives the specified trace on each open edge. At the vertex
the inverse parameter can cluster only on $[-1,1]$, where $g,h$
stay bounded, and the potential tends to zero. This proves continuity
and hence convexity on the closure. Along $z=i v$ as $v\downarrow0$
we have $x=y$ and both components of the gradient tend to
$\Phi(0)<0$. This proves the sign assertion. Multiplying $A$ by
$\rho>0$ changes $U(X)$ to $\rho^2 U(X/\rho)$.

\section{The coefficient at infinity}
By \eqref{large} and \eqref{point},
\[
 \frac{\nabla U-(x,y)}{C\sqrt t}=-\pi(s,c)+O(t^{-2}\log t),
 \qquad R=C\sqrt t(L+O(1)).
\]
Thus $C\sqrt t(s,c)=(y,x)/L+O(R/L^2)$ and
$W\operatorname{Im}z=O(t)=O(R^2/L^2)$. Substitution in the potential
gives $U-Q=-\pi xy/L+O(R^2/L^2)$. The identity
$L=2\log R+O(\log\log R)$ finishes the proof. \hfill$\square$

\section*{Verification and provenance}
\begingroup\small
Lean checks the determinant identity and the cancellation of the leading terms in the potential. A Python test using mpmath evaluates the boundary identity, the determinant and the diagonal coefficient. Neither verifies the analytic continuation, global inversion or uniform error estimate.

This article revises part of an \href{https://github.com/jiaruiz077-cloud/F06-math-/blob/a6778b69da1f477ab410123d702851d3b148f510/04-Explicit-Convex-Solutions-in-a-Quadrant.pdf}{earlier public preprint}. Generative AI contributed substantially to the mathematical arguments and writing. OpenAI Codex assisted with literature comparisons, revision, Lean proofs and finite checks. No external peer review is claimed.\par\endgroup

\end{document}